\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\newcommand{\per}{\mathrm{per}}
\newcommand{\PV}{\operatorname{PV}}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Geometry and Two-Sided Budget Stability of the Slit--Circle Contact Arc},pdfauthor={Lin Tao}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\R}{\mathbb R}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\SH}{\operatorname{SH}}
\newcommand{\dd}{\,\mathrm d}
\title{Geometry and Two-Sided Budget Stability of the Slit--Circle Contact Arc}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: 0009-0004-1291-515X}
\date{16 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Fix $0<b<1$, the slit $I=[0,b]$, and the unit circle $C$. We study the actual upper-semicontinuous subharmonic envelope with obstacle $0$ on $I$, obstacle $1$ on $C$, and logarithmic growth coefficient $\kappa$. For every fixed intermediate budget $\kappa_d<\kappa<K_b$, we prove that the support of the actual circle Riesz measure is exactly one nondegenerate closed arc centered at $-1$. Its half-width is continuous and nondecreasing in $\kappa$, with limits $0$ and $\pi$ at the lower and upper thresholds. The proof uses an obstacle-preserving one-sided reflection comparison, a direct submean pasting argument on the reflection axis, the true full-contact radial jump at $K_b$, and analytic continuation of the normal-derivative jump to rule out silent contact subarcs. A global bounded-potential argument gives atomlessness throughout the full parameter range. We also prove that the circle density is strictly increasing from either endpoint toward the center on the open contact arc. The arcs are strictly nested and their half-width satisfies a two-sided Lipschitz budget law on every compact interior interval. The quantitative proof uses the actual circle Dirichlet-to-Neumann system, half-order torsion, a local square-root expansion with a submean sign test, and tangent-disk Harnack. No endpoint-uniform constants, finite-degree attainability, or pointwise endpoint density law are asserted.
\end{abstract}
\noindent\textbf{Keywords.} potential theory, obstacle problems, contact sets, harmonic measure, free boundaries.

\section{Problem and main result}
Put
\[
 I=[0,b],\qquad C=\{|z|=1\},\qquad
 \Omega=\widehat{\C}\setminus I,
\]
and let
\[
 g(z)=g_\Omega(z,\infty)
 =\log\left|\Phi\left(\frac{2z}{b}-1\right)\right|,
 \qquad G_b=g(-1)=\operatorname{arcosh}(1+2/b),
 \qquad \kappa_d=G_b^{-1},
\]
where $\Phi(y)=y+\sqrt{y^2-1}$ is the exterior branch. For $\kappa>0$, define the actual envelope
\begin{equation}
 V_\kappa(z)=\left(\sup\left\{u\in\SH(\C):
 u\leq0\text{ on }I,\quad u\leq1\text{ on }C,\quad
 u(z)\leq\kappa\log|z|+O_u(1)\text{ as }z\to\infty\right\}\right)^*.
 \label{eq:envelope}
\end{equation}
Let
\[
 F_\kappa=\kappa g-V_\kappa,
 \qquad \nu_\kappa=-\frac1{2\pi}\Delta F_\kappa\big|_C.
\]
The Green convention throughout is
\[
 -\Delta_zG_\Omega(z,\zeta)=2\pi\delta_\zeta.
\]
Thus $\nu_\kappa$ is the actual positive circle component of the Riesz measure of the envelope, not a trial source.

Let $H$ be harmonic measure of the outer circle in $\D\setminus I$, with boundary values zero on both slit banks and one on $C$. Write $c_b=\lim_{s\downarrow0}H(b+s)/\sqrt{s}$. The interval is nonempty; the strict inequalities $\kappa_d<c_b\sqrt b/2<K_b$ are verified below. Define the true upper full-contact threshold
\begin{equation}
 K_b=\max_{|z|=1}\partial_rH(z).
 \label{eq:Kb}
\end{equation}
To verify the strict inequalities, note that $\kappa_dg\le1=H$ on $C$, with equality only at $-1$, and both functions vanish on the slit. Thus $H-\kappa_dg$ is strictly positive in the slit disk. Hopf's lemma in the right-tip square-root chart gives $c_b>2\kappa_d/\sqrt b$, since $g(b+s)=2\sqrt{s/b}+O(s)$. For the other inequality, extend $H$ outside the disk by $1+K_b\log|z|$; the circle jump is $K_b-H_r\ge0$. This extension, denoted $\widetilde H$, gives a subharmonic $\widetilde H-K_bg$ on $\Omega$ bounded at infinity and with zero slit trace, so it is nonpositive by the maximum principle. Equality at any interior point would force $H_r\equiv K_b$ on $C$ and then $H=1+K_b\log|z|$ by harmonic Cauchy uniqueness, contradicting the slit trace. A second application of Hopf at $b$ gives $c_b<2K_b/\sqrt b$. Here the slit Green formula implies $\cosh g(z)=(|z|+|z-b|)/b$, hence the asserted unique nondegenerate maximum on $C$.
For $\theta\in[0,2\pi]$, write $z=e^{i\theta}$ and define the contact set
\[
 \mathcal A_\kappa=\{z\in C:V_\kappa(z)=1\}.
\]

\begin{theorem}[Full intermediate-budget contact arc]\label{thm:main}
For every fixed $0<b<1$ and every $\kappa_d<\kappa<K_b$, there is a unique number $a_b(\kappa)\in(0,\pi)$ such that
\begin{equation}
 \boxed{\quad
 \supp\nu_\kappa=\mathcal A_\kappa
 =\{e^{i(\pi+t)}:|t|\leq a_b(\kappa)\}.
 \quad}
 \label{eq:main-support}
\end{equation}
Moreover,
\[
 a_b\in C((\kappa_d,K_b)),\qquad
 a_b(\kappa_1)\leq a_b(\kappa_2)\quad(\kappa_1<\kappa_2),
\]
and
\begin{equation}
 \lim_{\kappa\downarrow\kappa_d}a_b(\kappa)=0,
 \qquad
 \lim_{\kappa\uparrow K_b}a_b(\kappa)=\pi.
 \label{eq:endpoints}
\end{equation}
In fact the nesting is strict, and for every compact $J\Subset(\kappa_d,K_b)$ there are $0<c_{b,J}\le C_{b,J}<\infty$ for which
\begin{equation}\label{eq:quantitative-law}
c_{b,J}(\kappa_2-\kappa_1)\le a_b(\kappa_2)-a_b(\kappa_1)\le C_{b,J}(\kappa_2-\kappa_1)
\qquad (\kappa_1<\kappa_2,\ \kappa_1,\kappa_2\in J).
\end{equation}
\end{theorem}

\begin{corollary}[Strict spatial increase of the circle density]\label{cor:density}
On the open contact arc, $\nu_\kappa$ is absolutely continuous with a real-analytic density $\rho_\kappa(\theta)$ with respect to $\dd\theta$. It is symmetric about $\theta=\pi$ and
\[
 \rho_\kappa'(\theta)>0,
 \qquad \pi-a_b(\kappa)<\theta<\pi.
\]
Consequently the density is strictly positive at every interior point of the contact arc and strictly increases from either endpoint toward the center. No assertion is made about its endpoint value or endpoint asymptotics.
\end{corollary}

\section{Envelope facts and the actual circle measure}
The compact set $I\cup C$ is regular and the obstacle, after division by $\kappa$, is continuous on its two disjoint components. The weighted-extremal regularity theorem of Saff--Totik therefore gives continuity of $V_\kappa$ on $\C$; see \cite{SaffTotik}. Harmonic replacement shows that $V_\kappa$ is harmonic off $I\cup C$. In particular, $V_\kappa=0$ on $I$: the envelope is at most zero there and the zero function is admissible.

For each competitor the difference from $\kappa g$ is subharmonic on $\Omega$, extends subharmonically at infinity because it is bounded above there, and has nonpositive boundary limsup on the slit. The maximum principle, and then upper-semicontinuous regularization of the envelope, give the upper bound below; zero is admissible for the lower bound:
\begin{equation}
 0\leq V_\kappa\leq\kappa g,\qquad V_\kappa\leq1\text{ on }C,
 \label{eq:bounds}
\end{equation}
For a fixed $z_0\in I$, the competitor $\kappa\log|z-z_0|-A$ is admissible for all sufficiently large $A$. It gives the matching lower logarithmic growth, so the global Riesz mass is precisely $\kappa$ (harmonicity outside $C$ gives this also by radial flux at infinity). Consequently $F_\kappa$ is nonnegative superharmonic on $\Omega$, with zero slit trace, bounded at infinity, and with Riesz measure $\nu_\kappa$ supported on $C$. Riesz decomposition on the disk under the map $z\mapsto\Phi(2z/b-1)^{-1}$, or harmonic uniqueness for the difference with its Green potential, gives
\begin{equation}
 F_\kappa(z)=\int_CG_\Omega(z,\zeta)\,\dd\nu_\kappa(\zeta),
 \qquad z\in\Omega.
 \label{eq:greenrep}
\end{equation}
The measure $\nu_\kappa$ is positive and supported on $C$. Also, $\nu_\kappa\ne0$ whenever $\kappa>\kappa_d$: if it vanished, \cref{eq:greenrep} would give $F_\kappa=0$, hence $V_\kappa=\kappa g$, contradicting $V_\kappa(-1)\leq1<\kappa G_b$.

\begin{lemma}[Atomlessness at every budget]\label{lem:noatoms}
For every $\kappa>0$, the actual circle measure $\nu_\kappa$ has no atoms.
\end{lemma}
\begin{proof}
The continuity of $V_\kappa$ on the plane and the smoothness of $g$ in a neighborhood of $C$ imply that $F_\kappa=\kappa g-V_\kappa$ is bounded on a fixed closed collar of $C$ contained in $\Omega$. If $\nu_\kappa$ had an atom of mass $m>0$ at $\zeta_0\in C$, positivity and \cref{eq:greenrep} would give
\[
 F_\kappa(z)\geq mG_\Omega(z,\zeta_0)\longrightarrow+\infty
 \quad\text{as }z\to\zeta_0,\ z\in\Omega,
\]
because a Green function with an interior pole has a logarithmic singularity. This contradicts the collar bound. The argument uses the actual bounded potential at the given budget.
\end{proof}

\begin{lemma}[Contact localization]\label{lem:localization}
The actual circle Riesz support satisfies
\[
 \supp\nu_\kappa\subseteq\mathcal A_\kappa.
\]
\end{lemma}
\begin{proof}
If $z_0\in C$ has $V_\kappa(z_0)<1$, continuity gives a closed disk $D$ about $z_0$, disjoint from $I$, on which $V_\kappa\leq1-\eta$ for some $\eta>0$. Let $h$ be the harmonic extension to $D$ of the continuous boundary values $V_\kappa|_{\partial D}$. Since $V_\kappa$ is subharmonic, $h\geq V_\kappa$ in $D$; by the maximum principle, $h\leq1-\eta$ there. Replacing $V_\kappa$ by $h$ in $D$ is therefore a subharmonic pasting that respects the circle obstacle, does not meet the slit, and leaves the growth condition unchanged. The envelope maximality forces this replacement to equal $V_\kappa$, so $V_\kappa$ is harmonic in $D$. Its Riesz measure has no support near $z_0$. This proves the inclusion.
\end{proof}

\section{One-sided reflection and angular monotonicity}
For $\phi\in(0,\pi)$, let
\[
 R_\phi z=e^{2i\phi}\overline z.
\]
Choose the open half-plane $H_\phi$ with angular sector $(\phi,\phi+\pi)$; it does not contain the original slit $[0,b]$. Define
\begin{equation}
 W_\phi(z)=
 \begin{cases}
 \max\{V_\kappa(z),V_\kappa(R_\phi z)\},&z\in H_\phi,\\
 V_\kappa(z),&z\notin H_\phi.
 \end{cases}
 \label{eq:mixed}
\end{equation}
This is deliberately not the classical two-sided polarization: on the other half-plane it retains $V_\kappa$ instead of taking the minimum.

\begin{lemma}[Direct submean pasting]\label{lem:pasting}
The function $W_\phi$ in \cref{eq:mixed} is subharmonic on the whole plane.
\end{lemma}
\begin{proof}
Since $V_\kappa$ is continuous, the two definitions in \cref{eq:mixed} agree continuously on the reflection line, where $R_\phi z=z$. In either open half-plane, $W_\phi$ is subharmonic: it is either $V_\kappa$ or the maximum of the two subharmonic functions $V_\kappa$ and $V_\kappa\circ R_\phi$. Moreover,
\[
 W_\phi\geq V_\kappa\quad\text{everywhere},
 \qquad W_\phi=V_\kappa\quad\text{on the reflection line}.
\]
For any center $z_0$ on that line and any sufficiently small radius $r$ (indeed, any radius for which the circular means are defined),
\[
 W_\phi(z_0)=V_\kappa(z_0)
 \leq\frac1{2\pi}\int_0^{2\pi}V_\kappa(z_0+re^{it})\,\dd t
 \leq\frac1{2\pi}\int_0^{2\pi}W_\phi(z_0+re^{it})\,\dd t.
\]
Thus the submean inequality holds also at every point of the interface. Since $W_\phi$ is continuous, the local submean characterization proves that it is subharmonic on $\C$. This argument includes the origin; no interface smoothness, mollification, or removable-point step is needed.
\end{proof}

The original slit is contained in the unmodified half-plane, so its obstacle is unchanged. On $C$, both entries in the maximum are at most one. Reflection preserves $|z|$, so the logarithmic growth coefficient remains at most $\kappa$. Thus $W_\phi$ is admissible for the same envelope. By maximality, $W_\phi\leq V_\kappa$. Since $W_\phi\geq V_\kappa$ on $H_\phi$,
\begin{equation}
 V_\kappa(z)\geq V_\kappa(R_\phi z),\qquad z\in H_\phi.
 \label{eq:reflectionineq}
\end{equation}
For $\phi\in(\pi,2\pi)$, use instead the slit-free half-plane with angular sector $(\phi-\pi,\phi)$; this gives the reversed comparison on that half-plane. The slit remains unmodified in both cases.

\begin{lemma}[Angular monotonicity on every circle]\label{lem:angular}
For every $r>0$, the function $\theta\mapsto V_\kappa(re^{i\theta})$ is nondecreasing on $[0,\pi]$, nonincreasing on $[\pi,2\pi]$, and symmetric about $\pi$.
\end{lemma}
\begin{proof}
The proof of \cref{eq:reflectionineq} is independent of the radius, so fix $r>0$ and write $f(\theta)=V_\kappa(re^{i\theta})$. If $0\leq\theta_1<\theta_2\leq2\pi$ and $\theta_1+\theta_2<2\pi$, choose $\phi=(\theta_1+\theta_2)/2$. The point of angle $\theta_2$ lies in the selected slit-free half-plane and reflects to the point of angle $\theta_1$, so \cref{eq:reflectionineq} gives $f(\theta_2)\geq f(\theta_1)$. If $\theta_1+\theta_2>2\pi$, use the opposite slit-free half-plane and obtain $f(\theta_1)\geq f(\theta_2)$. Equality when the sum is $2\pi$ follows from conjugation invariance of the envelope. These comparisons give the asserted monotonicity and symmetry.
\end{proof}

In particular, the maximum of $V_\kappa$ on $C$ is attained at $-1$. By \cref{lem:localization} and $\nu_\kappa\ne0$, the contact set is nonempty, so $V_\kappa(-1)=1$. Angular monotonicity and continuity imply that $\mathcal A_\kappa$ is a closed arc centered at $-1$, possibly a point or the whole circle at this stage.

\section{The two true thresholds and the contact arc}
\subsection{Lower threshold and positive width}
If $\kappa>\kappa_d$, then $\kappa g(-1)>1$. Every contact point satisfies
\begin{equation}
 1=V_\kappa(z)\leq\kappa g(z),
\label{eq:excess-cap}
\end{equation}
so
\[
 \mathcal A_\kappa\subseteq\{z\in C:\kappa g(z)\geq1\}.
\]
The restriction $g|_C$ has its unique, nondegenerate maximum $G_b$ at $-1$. Hence the positive-excess set on the right is a centered cap whose half-width tends to zero as $\kappa\downarrow\kappa_d$. The contact arc has positive width for each $\kappa>\kappa_d$: otherwise it would be the singleton $\{-1\}$, and \cref{lem:localization} would force the nonzero measure $\nu_\kappa$ to be supported at that one point, contradicting \cref{lem:noatoms}.

\subsection{Upper threshold and full-circle contact}
If the whole circle is contact, the boundary values and harmonicity force
\begin{equation}
 V_\kappa=H\quad\text{in }\D\setminus I,
 \qquad V_\kappa=1+\kappa\log|z|\quad\text{for }|z|>1.
 \label{eq:fullcontact}
\end{equation}
The distributional circle contribution to $(2\pi)^{-1}\Delta V_\kappa$ then has density
\begin{equation}
 \frac{1}{2\pi}\bigl(\kappa-\partial_rH(e^{i\theta})\bigr)\dd\theta.
 \label{eq:radialjump}
\end{equation}
Subharmonicity requires this density to be nonnegative. Therefore full-circle contact is impossible when $\kappa<K_b$.

At $\kappa=K_b$, define the piecewise function by the right side of \cref{eq:fullcontact}. Its circle jump is nonnegative by the definition of $K_b$. Across the slit, the zero-trace harmonic function $H$ has positive inward normal derivative on both open banks by Hopf's lemma. The square-root charts at $0$ and $b$ give $H=O(|z-z_*|^{1/2})$ and $|\nabla H|=O(|z-z_*|^{-1/2})$; hence the flux through a radius-$r$ circle about either tip is $O(r^{1/2})$ and no endpoint atom occurs. Thus the zero extension across the slit is subharmonic. Together with the nonnegative circle jump, the piecewise function is globally subharmonic and admissible.

It is the envelope: in $\D\setminus I$, every admissible competitor is bounded above by $H$ by the maximum principle with boundary data at most zero on the slit and at most one on $C$. In $|z|>1$, subtract $1+K_b\log|z|$; the resulting subharmonic function is bounded above near infinity by the growth condition and has nonpositive boundary limsup on $C$, so the exterior maximum principle gives the same upper bound. Therefore \cref{eq:fullcontact} is exactly $V_{K_b}$.

The density in \cref{eq:radialjump} at $\kappa=K_b$ is nonnegative and real analytic. It is not identically zero on any open arc: otherwise real-analytic continuation would give $\partial_rH\equiv K_b$ on all of $C$, and harmonic Cauchy uniqueness would force $H=1+K_b\log|z|$ throughout the connected slit domain, contradicting $H=0$ on the slit. Thus the full-contact measure at $K_b$ assigns positive mass to every nonempty open circle arc.

We have proved that for $\kappa_d<\kappa<K_b$, the contact set is a proper, nondegenerate, closed centered arc:
\begin{equation}
 \mathcal A_\kappa=\{e^{i(\pi+t)}:|t|\leq a_b(\kappa)\},
 \qquad 0<a_b(\kappa)<\pi.
 \label{eq:contactarc}
\end{equation}

\section{The actual Riesz support is the entire contact arc}
On the open contact arc, $V_\kappa=1$. The envelope is harmonic on each side of $C$. Since $C$ is analytic and the boundary value is constant, Schwarz reflection for harmonic functions extends the interior and exterior harmonic representatives analytically across each compact subarc of the open contact arc. Their normal-derivative jump is therefore real analytic in the angular coordinate. This jump is precisely the density of $\nu_\kappa$ there.

Suppose a nonempty open subarc of the contact arc were silent. The analytic normal-derivative jump would vanish on that subarc and hence, by the identity theorem, on the entire connected open contact arc. By \cref{lem:localization}, the support of $\nu_\kappa$ is contained in the closed contact arc; if its density vanishes on the whole open arc, its support is contained in the two endpoints. Atomlessness then forces $\nu_\kappa=0$, contradicting its nonzero mass. Thus no open subarc is silent. Every neighborhood of every interior point of the contact arc has positive mass, and the endpoints belong to the support by closure. This proves
\[
 \supp\nu_\kappa=\mathcal A_\kappa.
\]
This argument does not assert that the density is pointwise positive before the optional corollary below; the main theorem only needs the absence of an open silent subarc.

\section{Monotonicity, continuity, and endpoint limits}
The admissible class increases with $\kappa$, so $V_{\kappa_1}\leq V_{\kappa_2}$ when $\kappa_1<\kappa_2$. Since both are bounded above by one on $C$,
\[
 \mathcal A_{\kappa_1}\subseteq\mathcal A_{\kappa_2},
 \qquad a_b(\kappa_1)\leq a_b(\kappa_2).
\]
This proves non-strict monotonicity.

The global scaling comparison follows by scaling every competitor at budget $\kappa_2$ by $\kappa_1/\kappa_2$, which preserves both obstacle inequalities:
\begin{equation}
 V_{\kappa_1}\leq V_{\kappa_2}
 \leq\frac{\kappa_2}{\kappa_1}V_{\kappa_1},
 \qquad 0<\kappa_1\leq\kappa_2.
 \label{eq:scaling}
\end{equation}
On every fixed compact set $K\subset\C$, continuity of $V_{\kappa_1}$ makes it bounded. Thus \cref{eq:scaling} implies local uniform convergence
\[
 V_{\kappa_n}\longrightarrow V_\kappa
 \quad\text{on compact subsets of }\C
 \qquad(\kappa_n\to\kappa>0).
\]
Consequently $\Delta V_{\kappa_n}\to\Delta V_\kappa$ distributionally. Choose a fixed collar of $C$ disjoint from $I$ and a smooth cutoff supported in that collar and equal to one near $C$. In this collar the global Riesz measure $(2\pi)^{-1}\Delta V_{\kappa_n}$ is exactly the circle component $\nu_{\kappa_n}$. Distributional convergence therefore gives convergence against smooth test functions on $C$; the uniform mass bound $\nu_{\kappa_n}(C)\leq\kappa_n$ and uniform approximation extend this to all continuous test functions. Hence
\begin{equation}
 \nu_{\kappa_n}\rightharpoonup\nu_\kappa.
 \label{eq:weaknu}
\end{equation}

Fix an interior parameter $\kappa$ and $\eta>0$. Since the support is the full contact arc, every open subarc strictly inside it, including subarcs arbitrarily close to either endpoint, has positive $\nu_\kappa$-mass. Portmanteau and \cref{eq:weaknu} imply that nearby measures charge each such subarc, so
\[
 \liminf_{n\to\infty}a_b(\kappa_n)\geq a_b(\kappa)-\eta.
\]
On each closed subarc strictly outside $\mathcal A_\kappa$, continuity of $V_\kappa$ gives uniform strict slack below one. The local uniform convergence in \cref{eq:scaling} preserves this slack for nearby parameters, so nearby contact sets cannot enter that closed subarc. Therefore
\[
 \limsup_{n\to\infty}a_b(\kappa_n)\leq a_b(\kappa)+\eta.
\]
Letting $\eta\downarrow0$ proves continuity on $(\kappa_d,K_b)$. In particular, weak convergence is used only after it has been obtained from local uniform convergence and a collar cutoff; weak convergence alone is not used as a support-continuity principle.

At the lower endpoint, \cref{eq:contactarc} and the positive-excess cap inclusion \cref{eq:excess-cap} show that $a_b(\kappa)$ is bounded by the half-width of $\{\kappa g\geq1\}$. The unique nondegenerate maximum of $g|_C$ at $-1$ makes this cap shrink to $-1$ as $\kappa\downarrow\kappa_d$. Thus $a_b(\kappa)\to0$.

At the upper endpoint, local uniform convergence and the collar argument give $\nu_\kappa\rightharpoonup\nu_{K_b}$ as $\kappa\uparrow K_b$. The full-contact measure $\nu_{K_b}$ assigns positive mass to every open circle arc. For each $\eta>0$, choose an open arc lying in $\{|t|>\pi-\eta\}$ in the coordinate $e^{i(\pi+t)}$. Portmanteau forces nearby $\nu_\kappa$ to charge that arc. Since their supports are centered arcs, this implies $a_b(\kappa)>\pi-\eta$ eventually. Therefore $a_b(\kappa)\to\pi$.

This completes the proof of \cref{thm:main}.

\section{Proof of the density corollary}
We prove \cref{cor:density}. The one-sided reflection comparison was proved for every point of the plane, not only for points on $C$. Therefore, for every radius $r>0$, the angular profile is nondecreasing on $[0,\pi]$. In the upper half-plane, away from the slit, $V_\kappa$ is harmonic. Its angular derivative
\[
 u(z)=\partial_\theta V_\kappa(z)
\]
is harmonic there because the rotation generator commutes with the Laplacian. Angular monotonicity gives $u\geq0$ both in the upper half-disk and in the upper exterior half-plane.

The function $u$ is not identically zero in the upper half-disk. Otherwise $V_\kappa$ would be radial there. For each $0<r<b$, continuity and $V_\kappa(r)=0$ on the slit would force $V_\kappa(re^{i\theta})=0$ for $0<\theta<\pi$. But the admissible competitor $\kappa_d g$ gives $V_\kappa\geq\kappa_d g>0$ off the slit, a contradiction. The strong minimum principle therefore gives $u>0$ throughout the upper half-disk.

On the upper open contact arc, $V_\kappa=1$, so the boundary trace of $u$ is zero. Harmonic reflection gives smooth boundary regularity there, and Hopf's lemma in the upper half-disk yields
\[
 \partial_r u_{\mathrm{in}}<0.
\]
On the exterior side, $u_{\mathrm{out}}\geq0$ and its boundary trace is zero; differentiability up to the analytic arc gives
\[
 \partial_r u_{\mathrm{out}}\geq0.
\]
The Riesz density is the normal-derivative jump
\[
 \rho_\kappa(\theta)=\frac1{2\pi}
 \left(\partial_rV_{\mathrm{out}}-
 \partial_rV_{\mathrm{in}}\right).
\]
Differentiating tangentially along the arc gives
\[
 \rho_\kappa'(\theta)=\frac1{2\pi}
 \left(\partial_r u_{\mathrm{out}}-
 \partial_r u_{\mathrm{in}}\right)>0,
 \qquad \pi-a_b(\kappa)<\theta<\pi.
\]
The density is real analytic by the Schwarz-reflection argument and symmetric under conjugation. Since it is nonnegative and strictly increasing toward the center on the upper half of the arc, it is strictly positive at every interior point. This proves the corollary.

\section{The actual circle Dirichlet-to-Neumann system}
Use now the physical angle $\phi=\arg z$ centered at $+1$. Put $f_\kappa(\phi)=1-V_\kappa(e^{i\phi})$ and $\beta_\kappa=\pi-a_b(\kappa)$. By the established geometry the full open slack interval is $I_\kappa=(-\beta_\kappa,\beta_\kappa)$, and the contact arc is its complement on $C$. We keep the fixed slit $I=[0,b]$ distinct from the angular intervals $I_\kappa$.

Let $\Lambda_{\rm in}$ be the interior DtN map in $\D\setminus I$, with zero data on the slit $I$, and let $\Lambda_{\rm out}^{(0)}$ be the exterior DtN map for variations with zero change in logarithmic coefficient at infinity. Choose radial normal conventions so both maps are positive. Their sum is
\begin{equation}
 A=\Lambda_{\rm in}+\Lambda_{\rm out}^{(0)}
   =2|D|_{\per}+S,\label{qe:2-1}
\end{equation}
where $|D|_{\per}$ has Fourier multiplier $|n|$ and $S$ has a $C^\infty$ kernel. Indeed, the difference between the interior slit-domain extension and the disk Poisson extension is generated by data on the slit, a positive distance from $C$; the circle-to-slit and slit-to-circle Poisson kernels are smooth in both circle variables. The exterior zero-logarithmic-coefficient map contributes one $|D|_{\per}$ on nonzero modes and a smooth finite-rank zero-mode term. Thus the principal coefficient in \eqref{qe:2-1} is exactly two. The form of $A$ is the sum of the two actual Dirichlet energies and has the Dirichlet-form positive-part property.

Let $\lambda_\kappa$ be the nonnegative actual circle jump measure. The interior function is $H$ minus the harmonic extension of $f_\kappa$ with zero slit data. The exterior function is $1+\kappa\log|z|$ minus the bounded exterior harmonic extension of $f_\kappa$. Hence the two radial derivatives at $C$ are $H_r-\Lambda_{\rm in}f_\kappa$ (inside) and $\kappa+\Lambda_{\rm out}^{(0)}f_\kappa$ (outside). Subtract inside from outside, and use the already proved distributional Riesz localization. This gives the weak complementarity system
\begin{equation}
 Af_\kappa=H_r-\kappa\quad\hbox{on }I_\kappa,
 \qquad Af_\kappa\ge H_r-\kappa\quad\hbox{on }C,
 \label{qe:2-2}
\end{equation}
where $H_r=\partial_rH|_C$. More precisely, $Af_\kappa-(H_r-\kappa)$ is $2\pi$ times the nonnegative actual circle Riesz measure, supported on the contact set and annihilating $f_\kappa$. This is the actual envelope jump relation.

Fix $\kappa_1<\kappa_2$ and put
\begin{equation}
 \Delta\kappa=\kappa_2-\kappa_1,\quad
 \beta_i=\beta_{\kappa_i},\quad
 \Delta a=a_b(\kappa_2)-a_b(\kappa_1)=\beta_1-\beta_2\ge0,
 \quad w=f_{\kappa_1}-f_{\kappa_2}.
 \label{qe:2-3}
\end{equation}
Then $w\ge0$, $w=0$ off the old slack interval $I_1=(-\beta_1,\beta_1)$, and
\begin{equation}
 Aw=\Delta\kappa\quad\hbox{on }I_2=(-\beta_2,\beta_2),
 \qquad Aw\le\Delta\kappa\quad\hbox{weakly on }I_1.
 \label{qe:2-4}
\end{equation}
The equality is on the smaller slack interval, where both obstacle equalities hold. On the entire old slack interval, $Af_{\kappa_1}=H_r-\kappa_1$ because it is slack for the first envelope, while the global obstacle inequality gives $Af_{\kappa_2}\ge H_r-\kappa_2$. Subtracting yields $Aw\le\Delta\kappa$ throughout $I_1$, including the swallowed strip. In particular, the upper-bound argument below uses this inequality on the complete old interval, whereas the lower-bound barrier uses $Aw=\Delta\kappa$ on $I_2$.

\section{Lower bound: strict nesting and the endpoint growth estimate}
\subsection{A uniform square-root lower barrier on the smaller slack interval}
Fix $J\Subset(\kappa_d,K_b)$. Continuity of $a_b$ gives uniform positive distances of $I_2$ endpoints from $0$ and from the angular cut at $\pm\pi$. On a fixed endpoint patch choose an interval $(\ell,e)$ with $e=\beta_2$ contained in $I_2$, with length in a fixed compact subinterval of $(0,1)$. Define
\[
 \psi_{\ell,e}(x)=\sqrt{(x-\ell)(e-x)}\,\mathbf1_{(\ell,e)}(x).
\]
With $\widehat{|D|u}(\xi)=|\xi|\hat u(\xi)$, $|D|_{\R}\psi_{\ell,e}=1$ on $(\ell,e)$. Periodic images and $S\psi_{\ell,e}$ are uniformly smooth and bounded on this fixed patch. Hence $A\psi_{\ell,e}\le M_J$ there. Choose $c_0M_J\le1$. From \eqref{qe:2-4},
\[
 A(w-c_0\Delta\kappa\psi_{\ell,e})\ge0
 \quad\hbox{on }(\ell,e),
\]
and the difference is nonnegative off that interval.

\begin{lemma}[Positive-part comparison]\label{lem:positivepart}
If $q\in H^{1/2}(C)$, $q\ge0$ off an open arc $I_0$, and $Aq\ge0$ weakly on $I_0$, then $q\ge0$ on $C$.
\end{lemma}
\begin{proof}
Let $q^- =\max\{-q,0\}$ and $q^+=\max\{q,0\}$. The negative part vanishes outside $I_0$. For each extension separately, taking the absolute value of the minimizing harmonic extension of $q$ gives an admissible extension of $|q|$ of no greater energy. The sum of the two minimizing energies therefore satisfies $\mathcal E_A(|q|,|q|)\leq\mathcal E_A(q,q)$; expanding $|q|=q^++q^-$ and $q=q^+-q^-$ gives $\mathcal E_A(q^+,q^-)\leq0$. Thus
\[
 \langle Aq,q^-\rangle
 =\mathcal E_A(q^+,q^-)-\mathcal E_A(q^-,q^-)
 \le-\mathcal E_A(q^-,q^-).
\]
Contracting the zero extension of $q^-$ toward the midpoint of the proper arc and then convolving with a nonnegative mollifier gives nonnegative tests in $C_c^\infty(I_0)$ converging in $H^{1/2}$, as in the interval comparison below. Hence the weak inequality makes the left side nonnegative. The energy therefore vanishes, and the slit-side energy forces $q^-=0$.
\end{proof}

Apply Lemma~\ref{lem:positivepart} to obtain, uniformly at either endpoint of $I_2$,
\begin{equation}
 w(\beta_2-d)\ge c_J\Delta\kappa\sqrt d,
 \qquad 0<d<d_0.
 \label{qe:3-1}
\end{equation}
The reflected statement holds at the negative endpoint. The barrier vanishes outside the smaller slack interval and may touch its endpoint; no artificial boundary condition is imposed at a moving free boundary.

\subsection{Strict nesting}
If the two slack intervals had a common positive endpoint $e$, then on the slack side \eqref{qe:3-1} would give $f_{\kappa_1}(e-s)\ge c_J\Delta\kappa\sqrt{s}$. On the contact side, $f_{\kappa_1}=0$. The singular integral formula for $|D|_{\per}$ then gives a negative contribution
\[
 |D|_{\per}f_{\kappa_1}(e+d)
 \le -c\Delta\kappa\int_0^{d_0}
       \frac{\sqrt{s}}{(d+s)^2}\,ds+O(1)
 \le -c'\Delta\kappa d^{-1/2}+O(1).
\]
The periodic image terms and $Sf_{\kappa_1}$ are bounded on the fixed patch. This contradicts the global obstacle inequality in \eqref{qe:2-2}, whose right side is bounded. Thus common endpoints are impossible. Since the arcs are nested by \cref{thm:main} and the all-radius angular comparison, nesting is strict for every ordered pair.

\subsection{Uniform upper growth estimate from the slack side}
We need the estimate
\begin{equation}
 f_\kappa(\beta_\kappa-d)\le C_Jd^{3/2},\qquad 0<d<d_0.
 \label{qe:3-2}
\end{equation}
The actual envelope is nonnegative and subharmonic and is uniformly bounded on a fixed collar of $C$ disjoint from the slit. Convolution regularization and
\[
 \Delta(V_{\kappa,\epsilon}^2)
 =2|\nabla V_{\kappa,\epsilon}|^2
  +2V_{\kappa,\epsilon}\Delta V_{\kappa,\epsilon}
\]
give a uniform local $W^{1,2}$ bound; the trace theorem gives a uniform $H^{1/2}(C)$ bound for $f_\kappa$.

There is a direct planar proof of \eqref{qe:3-2}. Set $e=e^{i\beta_\kappa}$ and use $\xi=-i\log(z/e)$ on a small fixed disk about the endpoint. The positive real ray is contact and the negative ray is slack. The chart radius can be chosen uniformly by compactness and continuity, with no other endpoint or slit present. In the coordinate $\zeta=\sqrt{\xi}$, $0<\arg\xi<2\pi$, the function
\[
 B(\zeta)=1-V_\kappa(e\exp(i\zeta^2))
\]
is bounded harmonic on an upper half disk and continuous with zero values on the real diameter. Odd reflection yields a harmonic function in a full disk. Its expansion is
\[
 B(\zeta)=a\Im\zeta+c\Im(\zeta^2)+O_J(|\zeta|^3)
\]
with uniform remainder by the interior derivative estimates. On $\zeta=i\sqrt d$ the value is nonnegative, so $a\ge0$. On the other hand $1-V_\kappa(e\exp(i\xi))$ is superharmonic across the cut, with value zero at the center. Its mean on $|\xi|=r$ is at most zero. The displayed expansion gives this mean as $2a\sqrt r/\pi+O_J(r^{3/2})$, since the second mode averages to zero. Hence $a=0$. The second mode also vanishes on the imaginary diameter, proving \eqref{qe:3-2}. This argument only uses the established single contact arc.

\subsection{Lower-Lipschitz consequence}
Let $e=\beta_2$ and suppose $\Delta a$ is smaller than the fixed chart radius. Evaluate \eqref{qe:3-1} at $x=e-d$ with $d=\Delta a$. This point is in the smaller slack interval. Its distance to the old endpoint $\beta_1$ is exactly $\Delta a+d=2\Delta a$. Since $0\le w\le f_{\kappa_1}$,
\[
 c_J\Delta\kappa\sqrt{\Delta a}
 \le w(\beta_2-\Delta a)
 \le f_{\kappa_1}(\beta_2-\Delta a)
 \le C_J(2\Delta a)^{3/2}.
\]
Thus $\Delta a\ge c'_J\Delta\kappa$. For increments larger than the fixed chart radius, continuity and strict nesting on compact $J$ give the same inequality after decreasing the constant. This proves the lower bound in \eqref{eq:quantitative-law}.

\section{Upper bound: zero extension, positive images, and endpoint Harnack}
\subsection{The exact periodic/PV subtraction}
For smooth periodic $p$ and compactly supported $q_0$, use the normalization
\[
 |D|_{\per}p(x)=\frac1\pi\PV\int_\R\frac{p(x)-p(y)}{(x-y)^2}\,dy,
 \qquad
 |D|_\R q_0(x)=\frac1\pi\PV\int_\R\frac{q_0(x)-q_0(y)}{(x-y)^2}\,dy.
\]
Let $I=(l,r)\Subset(-\pi,\pi)$, and let $q_0$ be the zero extension of $q$ from $I$, while $q_p$ is its periodic extension. For $x\in I$, subtracting the two full-line PV expressions cancels the $q(x)$ term exactly:
\begin{equation}
 |D|_\R q_0(x)-|D|_{\per}q_p(x)
 =\frac1\pi\int_\R\frac{q_p(y)-q_0(y)}{(x-y)^2}\,dy
 =\frac1\pi\sum_{j\ne0}\int_I
       \frac{q(t)}{(x-t-2\pi j)^2}\,dt.
 \label{qe:4-1}
\end{equation}
The image sum is positive when $q\ge0$ and has no PV singularity. If $2\pi-|I|\ge\delta>0$, its kernel is uniformly smooth and
\begin{equation}
 \big\||D|_\R q_0-|D|_{\per}q_p\big\|_{L^\infty(I)}
 \le C_\delta\|q\|_{L^\infty(I)}.
 \label{qe:4-2}
\end{equation}
The identity extends distributionally to $q\in H^{1/2}(\R)$ supported in $\overline I$, by smooth approximation.

\subsection{The full-interval torsion comparison}
Set $q=w/\Delta\kappa$. By \eqref{qe:2-4}, $q\ge0$, $q=0$ off $I_1$, and $Aq\le1$ weakly on $I_1$. The Green comparison \cref{eq:scaling} gives
\begin{equation}
 0\le q=\frac{V_{\kappa_2}-V_{\kappa_1}}{\Delta\kappa}
 \le\frac{V_{\kappa_1}}{\kappa_1}\le\frac1{\kappa_-}.
 \label{qe:4-3}
\end{equation}
The trace bound gives $q\in H^{1/2}(C)$; because it vanishes off the proper arc $I_1$, its zero extension belongs to $H^{1/2}(\R)$. On $J$,
\[
 2\pi-|I_1|\ge2a_b(\kappa_-)>0.
\]
Combining \eqref{qe:2-1}, \eqref{qe:4-1}--\eqref{qe:4-3}, and the smoothness of $S$ yields
\begin{equation}
 |D|_\R q_0\le C_{b,J}\quad\hbox{weakly on }I_1.
 \label{qe:4-4}
\end{equation}
For $I_1=(l,r)$ define
\[
 \psi_I(x)=\sqrt{(x-l)(r-x)}\,\mathbf1_I(x).
\]
The standard one-dimensional half-Laplacian torsion identity with the above normalization is $|D|_\R\psi_I=1$ on $I$; it is the interval case of the fractional power-function formula \cite{Dyda}. Directly, after translation to $(-R,R)$ the upper half-plane extension is $\Re(\sqrt{R^2-z^2}+iz)$ with the root positive at zero. It decays at infinity and its negative vertical derivative is one on the interval. Choose $C\ge C_{b,J}$ and set $h=q_0-C\psi_I$. Then $h=0$ off $I$ and $|D|_\R h\le0$ weakly in $I$. Testing against $h^+$ gives
\[
 0\ge\langle |D|h,h^+\rangle
 =\mathcal E(h^+,h^+)-\mathcal E(h^-,h^+)
 \ge\mathcal E(h^+,h^+)\ge0,
\]
so $h^+=0$ and
\begin{equation}
 0\le q(x)\le C_{b,J}\sqrt{(x-l)(r-x)}
 \le C_{b,J}\sqrt{\operatorname{dist}(x,\partial I_1)}.
 \label{qe:4-5}
\end{equation}
At the critical trace exponent, the weak positive-part test is justified by first contracting the nonnegative test about the midpoint of $I$ and then convolving with a nonnegative mollifier; the approximants are nonnegative smooth tests compactly supported in $I$ and converge in $H^{1/2}(\R)$. This avoids an artificial inner boundary. The comparison is on the complete old slack interval, not a truncated endpoint patch.

\subsection{The square-root chart and Harnack lower growth}
Let $e=e^{i\beta_1}$ be the positive endpoint of the old slack interval. In the local logarithm chart
\begin{equation}
 \xi=-i\log(z/e),\qquad \zeta=\sqrt\xi,
 \label{qe:4-6}
\end{equation}
choose the branch with $\arg\xi\in(0,2\pi)$. The contact side is the positive real $\xi$-ray, while the old slack side is the negative real ray. The two banks of the contact cut map to the real diameter, and the swallowed point $\phi=\beta_1-d$ maps to $\zeta=i\sqrt d$. Put $u_\kappa=\partial_\phi V_\kappa$. By the all-radius angular comparison proved above, $U_1(\zeta)=u_{\kappa_1}(z(\zeta))$ is nonnegative harmonic in a fixed upper half-disc and vanishes on the two banks of the contact cut. It is not identically zero, so it is strictly positive inside.

Choose $\rho>0$ uniformly small on $J$ so that the tangent disk $B(i\rho,\rho)$ lies in the upper half-disc and its center corresponds to $\xi=-\rho^2$, a point strictly inside the true slack interval. Since $\beta_\kappa$ stays uniformly away from zero and the opposite endpoint on compact $J$, this test point remains separated from both tips. The Green parameter comparison and interior harmonic derivative convergence imply continuity of $\kappa\mapsto U_\kappa(i\rho)$; compactness gives
\[
 m_J:=\inf_{\kappa\in J}U_\kappa(i\rho)>0.
\]
Harnack's inequality in $B(i\rho,\rho)$ gives, for $0<y<\rho$,
\[
 U_\kappa(iy)\ge\frac{y}{2\rho-y}U_\kappa(i\rho)
 \ge\frac{m_J}{2\rho}y.
\]
With $y=\sqrt d$, integrate the tangential derivative from $\beta_1-d$ to the contact endpoint $\beta_1$ to obtain
\begin{equation}
 f_{\kappa_1}(\beta_1-d)\ge c_Jd^{3/2},\qquad 0<d<d_0.
 \label{qe:4-7}
\end{equation}
This is a lower bound obtained from Harnack; it is not an upper boundary estimate and does not require removing a singular endpoint mode.

\subsection{Upper-Lipschitz consequence and large increments}
For every $\Delta a>0$, choose
\[
 d=\min\{\Delta a/2,d_0/2\}.
\]
Then $0<d<d_0$ and $d<\Delta a$, so $\phi=\beta_1-d$ lies in the swallowed strip $I_1\setminus I_2$. Thus $f_{\kappa_2}=0$ and $w=f_{\kappa_1}$ there. Its distance to the old endpoint is $d$. Combining \eqref{qe:4-5} and \eqref{qe:4-7},
\[
 c_Jd^{3/2}\le w(\beta_1-d)
 \le C_{b,J}\Delta\kappa\sqrt d,
\]
which gives $d\le C_J\Delta\kappa$. If $\Delta a<d_0$, then $d=\Delta a/2$ and hence $\Delta a\le2C_J\Delta\kappa$. If $\Delta a\ge d_0$, then $d=d_0/2$, so $\Delta\kappa\ge d_0/(2C_J)$; since $\Delta a\le\pi$, we again obtain $\Delta a\le C'_J\Delta\kappa$ after enlarging the constant. Reflection $\phi\mapsto-\phi$ gives the identical estimates at the negative endpoint.

\section{Scope and attribution}
The author's work on intermediate raw moments uses the same envelope and the two thresholds. The results here concern its entire contact arc and the dependence of both endpoints on the budget.

The result concerns the actual upper-semicontinuous envelope and its actual circle Riesz measure for each fixed $0<b<1$ and $\kappa_d<\kappa<K_b$. The result does not claim nesting of the Riesz measures, differentiability of the half-width, a density formula at the endpoints, uniformity as $b\to0$ or $b\to1$ or as budgets approach the two thresholds, or finite-degree polynomial attainability.

The reflection construction is an obstacle-preserving one-sided comparison. It is not the standard two-sided polarization, which assigns the maximum on one half-space and the minimum on the other. The latter is part of the classical rearrangement framework of Baernstein--Taylor \cite{BaernsteinTaylor}. We do not claim novelty for polarization, the submean characterization of subharmonicity, harmonic Schwarz reflection, Hopf's lemma, analytic continuation, or the weighted-extremal continuity framework of Saff--Totik \cite{SaffTotik}. The problem-specific conclusion is the exact support identity for the actual circle Riesz measure over the full intermediate-budget interval, together with continuity, strict nesting and the two-sided compact-budget law for the half-width, and the spatial density monotonicity corollary. The literature comparison is targeted, not exhaustive; no absolute priority claim is made.

\section*{Declarations}
\noindent Funding. No external funding was received.\\
Conflicts of interest. The author declares no conflicts of interest.\\
Data availability. All arguments are analytical. No datasets were generated.\\
AI assistance. OpenAI tools assisted with drafting, mathematical reasoning, proof checking and editing. The author is responsible for the manuscript.


\begin{thebibliography}{9}
\bibitem{BaernsteinTaylor}
A. Baernstein II and B. A. Taylor,
``Spherical rearrangements, subharmonic functions, and $*$-functions in $n$-space,''
\emph{Duke Mathematical Journal} \textbf{43} (1976), 245--268.
DOI: \href{https://doi.org/10.1215/S0012-7094-76-04322-2}{10.1215/S0012-7094-76-04322-2}.

\bibitem{SaffTotik}
E. B. Saff and V. Totik,
\emph{Logarithmic Potentials with External Fields},
2nd ed., Grundlehren der mathematischen Wissenschaften 316,
Springer, 2024. DOI: \href{https://doi.org/10.1007/978-3-031-65133-5}{10.1007/978-3-031-65133-5}.
\bibitem{Dyda}
B. Dyda, \emph{Fractional calculus for power functions and eigenvalues of the fractional Laplacian},
Fract. Calc. Appl. Anal. \textbf{15} (2012), 536--555; arXiv:1103.3387.

\bibitem{Riesz}
M. Riesz, \emph{Int\'egrales de Riemann--Liouville et potentiels}, Acta Sci. Math. (Szeged) \textbf{9} (1938), 1--42.

\bibitem{GT}
D. Gilbarg and N. S. Trudinger, \emph{Elliptic Partial Differential Equations of Second Order}, Springer, 2001.
\end{thebibliography}
\end{document}